\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.3cm,textheight=25.3cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fourth-order vertical jets and polarizable step-two Carnot groups},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Carnot groups, H-type deviation, polarizability, sub-Laplacian, vertical jets}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Vertical jets and polarizable step-two groups]{Fourth-order vertical jets and polarizable step-two Carnot groups}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 22E25; Secondary 35H20, 53C17}
\keywords{Carnot groups, H-type deviation, polarizability, sub-Laplacian, vertical jets}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dist}{\operatorname{dist}}
\begin{document}
\begin{abstract}
We disprove Tyson's horizontal-section characterization of the H-type deviation by exhibiting free step-two Carnot groups of rank $m\ge3$ with vanishing horizontal-section $N\Delta_\infty N$ and strictly positive deviation. In each fixed pair of layer dimensions, we prove that the normalized vertical jets of orders zero, two and four of $N\Delta_\infty N$ along the horizontal unit sphere are linearly equivalent to the H-type deviation. In particular a step-two Carnot group is polarizable if and only if it admits a vertical inner product making it of H-type.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Subelliptic potential theory on stratified groups combines the anisotropic scaling of the group law with differential operators generated by its first layer. Folland \cite{Folland} constructed homogeneous fundamental solutions for sub-Laplacians on stratified groups, and Kaplan \cite{Kaplan} obtained elementary formulas on the class now known as groups of Heisenberg type. Balogh and Tyson \cite{BT} used nonlinear potential theory to develop horizontal polar coordinates in polarizable Carnot groups, with explicit formulas for H-type groups. This links a condition on a fundamental-solution gauge to geometric integration on the group. In step two, it is natural to ask how much of the algebraic structure can be recovered from the behavior of the gauge on, or near, the horizontal layer.

Let $V\oplus Z$ be a step-two stratified real Lie algebra with its first layer $V$ endowed with an inner product, and $Z=[V,V]$. Denote $m=\dim V$, $d=\dim Z$ and $Q=m+2d$. Write $G$ for the corresponding simply connected Carnot group in exponential coordinates, with law
\[
 (x,z)(x',z')=(x+x',z+z'+[x,x']/2),\qquad
 \delta_t(x,z)=(tx,t^2z).
\]
For a vertical covector $\lambda\in Z^*$ define the skew-adjoint operator $J_\lambda$ on $V$ by
\[
 \langle J_\lambda x,v\rangle=\lambda([x,v]).
\]
Using an orthonormal horizontal basis and any chosen vertical coordinates, the horizontal derivative and the two differential operators are
\[
 Df=\nabla_x f+\tfrac12J_{\nabla_zf}x,\qquad
 \Delta_H=\sum_i D_i^2,\qquad
 \Delta_\infty f=\tfrac12 Df\cdot D|Df|^2.
\]
We use the positive fundamental solution $u$ of $-\Delta_H$ with Lebesgue Haar measure. By the Folland fundamental-solution theory cited in \cite{Tyson}, it is homogeneous of degree $2-Q$, and $N=u^{1/(2-Q)}$ is homogeneous of degree one and smooth and positive away from the identity. A group is polarizable if $N$ is infinity-harmonic on that complement, in the sense of \cite[Definition 5.1]{Tyson}. Changing the normalization of Haar measure multiplies $N$ by a positive scalar.

For any positive definite inner product on $Z^*$ one can take the supremum of $m^{-1/2}\|I+J_\lambda^2\|_{\rm HS}$ over its unit covectors. The infimum over these inner products is the H-type deviation $\delta(G)$ of Tyson \cite{Tyson}; this is equivalent to the original optimization over vertical metrics by duality. The group is of nascent H-type if some vertical metric gives $J_\lambda^2=-|\lambda|^2 I$ for all covectors. Kaplan's formula for the fundamental solution gives polarizability in this case, see \cite[Theorem 1.3 and Section 5]{Tyson}. Tyson's Conjectures 1.6 and 5.3 propose that the supremum of $|N\Delta_\infty N|$ on the horizontal section controls $\delta(G)^2$ from above and below. His Theorem 5.4 verifies the proposed comparison in a specific anisotropic Heisenberg family. Conjecture 5.2 asks whether all polarizable Carnot groups are nascent H-type groups of step two. Nalon and Tyson \cite{NT} established further algebraic properties of the H-type deviation, including extremality of free step-two groups of fixed rank and existence of a vertical metric realizing the deviation.

We use the published free-group deviation value and show that the horizontal-section comparison cannot hold in this full generality. We then give a substitute finite-jet comparison and settle the step-two part of the polarizability question. The use of vertical derivatives is natural because horizontal symmetry can conceal non-H-type bracket behavior in the restriction to the horizontal section. The quantitative result compares finitely many normalized gauge derivatives with the optimized algebraic deviation, with constants depending on the two fixed layer dimensions.

To compare vertical derivatives across bracket parameters, use the distinguished inner product on the vertical covectors:
\begin{equation}\label{norm}
 |\lambda|_0^2=-\frac1m\operatorname{tr}J_\lambda^2 .
\end{equation}
It is positive definite because $J_\lambda=0$ forces $\lambda$ to vanish on $[V,V]=Z$. Use this inner product and its dual on $Z$ to specify orthonormal vertical coordinates. Write $\widehat N$ for the constant multiple of the fundamental-solution gauge $N$ normalized by $\fint_{|x|=1}\widehat N(x,0)^4=1$. Put
\[
 \mathcal E(G)=
 \max_{j=0,2,4}\sup_{|x|=1}
 \left\|\partial_z^j[\widehat N\Delta_\infty\widehat N](x,0)\right\|,
\]
using the tensor norms induced by the distinguished dual coordinates. A vertical rotation leaves this number unchanged.

\begin{theorem}\label{free}
For every rank $m\ge3$, the free step-two Carnot group with its standard horizontal metric has $N\Delta_\infty N(x,0)=0$ at every $x\ne0$, whereas its H-type deviation satisfies $\delta(G)^2=(m-2)/m$. Consequently the lower bound asserted in Tyson's Conjectures 1.6 and 5.3 is false.
\end{theorem}

\begin{theorem}\label{jets}
For every fixed pair of realizable dimensions $m,d$ of a step-two stratified algebra there are constants $0<c_{m,d}\le C_{m,d}<\infty$ such that
\[
 c_{m,d}\delta(G)\le\mathcal E(G)\le C_{m,d}\delta(G)
\]
for every such group with horizontal inner product. In particular, simultaneous vanishing of the three jets of orders zero, two and four is equivalent to the existence of an H-type vertical metric. Every polarizable step-two Carnot group is therefore nascent H-type.
\end{theorem}
The results raise questions about lowering the jet order, constants uniform in the layer dimensions, and the corresponding rigidity problem in higher-step groups.

Section~\ref{sec:free} proves Theorem~\ref{free} by symmetry; Section~\ref{sec:heat} establishes vertical convexity and bracket dependence of the gauge. Section~\ref{sec:rigid} derives the fourth-order criterion, Section~\ref{sec:infinitesimal} computes its linearized kernel, and Section~\ref{sec:quant} proves the quantitative equivalence.

\section{Failure of the horizontal-section test}\label{sec:free}
For the free step-two group let $V=\R^m$, $Z=\Lambda^2V$, and $[x,y]=x\wedge y$. Each $O\in O(m)$ induces the group automorphism $(x,z)\mapsto(Ox,(\Lambda^2O)z)$. It preserves the Lebesgue Haar measure (absolute determinant one on both layers) and the horizontal inner product, hence commutes with the sub-Laplacian. Uniqueness of the homogeneous positive fundamental solution with its fixed normalization implies that $N$ is invariant under these automorphisms. The restriction to $z=0$ is therefore radial, and homogeneity gives $N(x,0)=c|x|$ for some $c>0$. The gauge is even in $z$; a proof for all step-two groups is given in Section~\ref{sec:heat}. Consequently at $(x,0)$ the horizontal gradient is $DN=cx/|x|$. The horizontal line in direction $x$ remains at zero vertical coordinate, because $[x,x]=0$, and on a neighborhood of the initial point along this line $|DN|^2=c^2$. Thus $DN\cdot D|DN|^2=0$ at the point, giving the asserted infinity-harmonic value on the horizontal section. Multiplication by a constant does not alter that vanishing.

A free step-two group with $m\ge3$ has rank-two nonzero skew forms among its $J_\lambda$ (take a decomposable two-form). It cannot satisfy the Clifford condition for any positive vertical metric: after rescaling that covector to a vertical unit covector its matrix still has an $(m-2)$-dimensional kernel. The precise squared deviation $\delta^2=(m-2)/m$ is Tyson's calculation \cite[(3.9)]{Tyson}, also recalled in \cite{NT}. This proves Theorem~\ref{free}.

\section{Regularity, parameter dependence and vertical convexity of the Folland gauge}\label{sec:heat}
We establish vertical evenness of Folland's gauge $N$, strict positivity of its vertical Hessian on $\{z=0,x\ne0\}$, and smooth dependence on spatial and bracket variables. The step-two Mehler heat-kernel formula supplies these properties with locally uniform parameter bounds.

Represent the bracket by a surjective linear map $\Lambda^2V\to Z$. For $t>0$ let $p_t(x,z)$ denote the heat kernel of $\Delta_H/2$, so the horizontal law is standard Euclidean Brownian motion. Use the central Fourier transform convention
$\widetilde p_t(x,\lambda)=\int e^{-i\lambda\cdot z}p_t(x,z)\,dz$.
Let $S_\lambda=(-J_\lambda^2)^{1/2}$ be the positive semidefinite square root. Define the even scalar functions on the real line
\[
 \varphi(s)=s/\sinh s,\qquad \chi(s)=s\coth s
\]
with both assigned value one at zero. The transformed heat kernel is
\begin{equation}\label{heat}
 \widetilde p_t(x,\lambda)=(2\pi t)^{-m/2}
 \det\!\left[\varphi(tS_\lambda/2)\right]^{1/2}
 \exp\left(-\frac1{2t}\langle\chi(tS_\lambda/2)x,x\rangle\right).
\end{equation}
Here functions of a symmetric matrix are defined by the real spectral calculus. We recall the derivation to fix the constants. Fourier transformation in the vertical variables changes the generator to
\[
 \tfrac12\Delta_x+\tfrac i2(J_\lambda x)\cdot\nabla_x
                     -\tfrac18|J_\lambda x|^2.
\]
Orthogonally decompose the skew matrix into two-dimensional rotation blocks and zero blocks. The transformed kernel from the origin is invariant under rotations in each such block: the heat process and area pairing commute with these rotations. The angular first-order term is thus zero. In a coordinate of a block with singular value $s$, the remaining operator is $\tfrac12\partial_x^2-(s^2/8)x^2$. The heat kernel from zero is the centered oscillator Gaussian
\[
 \left(\frac{s/2}{2\pi\sinh(ts/2)}\right)^{1/2}
     \exp\left(-\tfrac{s}{4}\coth(ts/2)x^2\right).
\]
Indeed the ansatz $A(t)e^{-b(t)x^2/2}$ satisfies $b'=s^2/4-b^2$ and $A'/A=-b/2$, with the displayed solution and Euclidean delta initial limit. At $s=0$ it reduces to the one-dimensional free Gaussian. Multiplying the independent coordinate kernels gives \eqref{heat}. Uniqueness of the scalar heat equation with the nonnegative quadratic killing potential justifies the identification: its sub-Markov semigroup is given by the Brownian Feynman--Kac formula, or equivalently by exhausting bounded regions with the standard heat uniqueness argument. The partial Fourier transform of the group heat kernel is dominated in absolute value by the horizontal Gaussian and has the same delta initial trace, and angular invariance reduces it to this scalar equation.

Formula \eqref{heat} is positive and even in $\lambda$ for all real $x,\lambda$. To differentiate \eqref{heat} with respect to bracket parameters, we use matrix divided differences, including at repeated eigenvalues. Set $T_\lambda=iJ_\lambda/2$, a Hermitian matrix. Since $\varphi,\chi$ are even, the matrix expressions in \eqref{heat} are equally the corresponding functions of $tT_\lambda$. For $t=1$ the conditional characteristic function of the vertical coordinate given horizontal endpoint $x$ is
\[
 \Phi_J(x,\lambda)=
     \exp\left(\tfrac12\operatorname{tr}\log\varphi(T_\lambda)
           -\tfrac12\langle(\chi(T_\lambda)-I)x,x\rangle\right).
\]
The real functions $\log\varphi(s)$ and $\chi(s)$ are smooth at zero and have all positive-order derivatives bounded on the real line. This follows from the expansions at zero and, for $|s|$ large, their respective expressions $\log(2|s|)-|s|+O(e^{-2|s|})$ and $|s|+O(|s|e^{-2|s|})$, with differentiated exponentially decaying remainders.

For fixed matrix size the $j$-th differential of a smooth real function of a Hermitian matrix has norm bounded by a constant depending on the size, $j$, and the supremum of the $j$-th scalar derivative. To see this, express it in a spectral basis as a sum over at most $m^{j+1}$ products of spectral projections and the direction matrices, with divided differences of order $j$ as coefficients, summed over permutations of directions. The formula follows by differentiating matrix polynomials and extending by approximation on a compact interval containing the spectrum and a neighborhood of it, approximating the scalar derivative of order $j$ uniformly by polynomials and integrating successively to approximate all lower derivatives. Repeated arguments of the divided differences are interpreted continuously. Each divided difference is bounded by $\|f^{(j)}\|_\infty/j!$, from its integral over the standard simplex (the iterated fundamental theorem of calculus). This proves the asserted bound, including at repeated eigenvalues.

As $J_\lambda$ depends linearly on $\lambda$, the surjectivity of the bracket ensures that $\|J_\lambda\|_{\rm HS}\ge c|\lambda|$ in a neighborhood of any fixed full-rank bracket, uniformly on compact sub-neighborhoods. Some eigenvalue of $T_\lambda$ then has absolute value at least $c'|\lambda|$. The scalar function $\varphi$ takes values in $(0,1]$ and decays as $O((1+|s|)e^{-|s|})$, so the determinant factor above decays as a polynomial times $e^{-c''|\lambda|}$. Also $\chi(s)\ge1$ for real $s$. Its positive matrix difference from $I$ gives an exponential of magnitude at most one in the $x$-dependent factor. Differentiating the expression for $\Phi_J$ in the bracket entries, $x$ and $\lambda$ uses the bounded positive-order matrix differentials just described; derivatives through $T_\lambda$ in the bracket variables cost powers of $|\lambda|$, and the undifferentiated matrix $\chi(T_\lambda)$ grows at most linearly in $|\lambda|$. Thus each fixed family of derivatives is bounded by
\[
 C(1+|x|)^C(1+|\lambda|)^C e^{-c|\lambda|}
\]
with constants locally uniform in full-rank bracket parameters. Fourier inversion shows the conditional density $p_J(x,z)$ at time one is smooth in all the variables and bracket parameters, and has every Schwartz seminorm in $z$ bounded by a polynomial in $1+|x|$, locally uniformly in the bracket including its derivatives: multiplication by $z$ corresponds to Fourier differentiation, and $z$ derivatives correspond to multiplication by powers of $\lambda$, both controlled by the bound. Conditional positivity and normalization follow also from the heat-process interpretation; equivalently the marginal at $\lambda=0$ is the horizontal Gaussian. The strict positivity and evenness of $\Phi_J$ give evenness of the density and the following second directional derivative at zero:
\begin{equation}\label{hess}
 \partial_v^2p_J(x,0)=-(2\pi)^{-d}
 \int_{\R^d}(v\cdot\lambda)^2\Phi_J(x,\lambda)\,d\lambda<0
 \qquad(v\ne0).
\end{equation}
The integral is finite and strictly positive before the minus sign because the integrand is positive except on a hyperplane.

These estimates give smooth bracket dependence of the time-one conditional density and strict negativity of its vertical Hessian at zero. By Brownian scaling the Folland fundamental solution of $-\Delta_H$ is
\begin{equation}\label{potential}
 u_J(x,z)=\frac12(2\pi)^{-m/2}
 \int_0^\infty t^{-Q/2}e^{-|x|^2/(2t)}p_J(x/\sqrt t,z/t)\,dt .
\end{equation}
Indeed this is half the time integral of the generator-$\Delta_H/2$ heat kernel. On a compactly supported test function integrate the heat equation from time zero to infinity. The initial term is the point mass and the late-time term tends to zero by scaling and boundedness of the time-one density on compact sets. The integral is locally finite by the probability bound at early times and the late-time $t^{-Q/2}$ decay, with $Q>2$. Scaling shows homogeneity of degree $2-Q$; uniqueness of the homogeneous fundamental solution identifies it with Folland's kernel.

For $x$ in a compact region bounded away from zero and $z$ in a compact region, arbitrary finitely many derivatives in the bracket parameters and spatial variables may be taken under this integral. At small time the Gaussian $e^{-|x|^2/(2t)}$ absorbs the polynomial factors in $1+|x|/\sqrt t$, the $z$-derivative powers of $1/t$, and the derivatives of the Gaussian. At large time the argument remains bounded and $t^{-Q/2}$ is integrable, with additional spatial derivative powers no worse than that decay. These bounds are locally uniform in full-rank bracket parameters. In particular $u_J$ is even in $z$ and by \eqref{hess} has strictly negative vertical Hessian at $(x,0)$, for all $x\ne0$. Since $N=u_J^{1/(2-Q)}$ and $1/(2-Q)<0$, its vertical Hessian is strictly positive there; the first vertical derivative vanishes by evenness. The normalized gauge $\widehat N$ retains these properties and depends smoothly on the bracket by integrating its positive horizontal fourth power over the compact unit sphere.

\section{A fourth-order rigidity criterion}\label{sec:rigid}
We establish a fourth-order jet criterion under the regularity and convexity properties of the Folland gauge proved in Section~\ref{sec:heat}. Let $N$ be any smooth positive one-homogeneous function for the group dilations near $z=0,x\ne0$, even in $z$, with positive definite vertical Hessian at $z=0$. Set
\[
 F=N^4,\qquad H=\frac{|DF|^2}{16F},\qquad
 R=DF\cdot DH-8H^2=8F^{5/4}\Delta_\infty N.
\]
The last identity follows from $H=N^2|DN|^2$ and $DF=4N^3DN$ by differentiating the product. If $N^{2-Q}$ is horizontally harmonic, the chain rule gives
\[
 \Delta_HF=4(Q+2)H:
\]
explicitly differentiating $F^{(2-Q)/4}$ gives
$F\Delta_HF=(Q+2)|DF|^2/4$. We denote ordinary homogeneous Taylor components in the vertical variable by subscripts $[j]$. Suppose
\begin{equation}\label{van}
 R_{[0]}=R_{[2]}=R_{[4]}=0,\qquad
 (\Delta_HF-4(Q+2)H)_{[0]}=(\Delta_HF-4(Q+2)H)_{[2]}=0.
\end{equation}
We show that \eqref{van} forces the bracket to be of H-type. Throughout put $r=|x|$ and let $A=A(x)$ be the symmetric matrix determined by $\lambda^{\mathsf T}A\lambda=|J_\lambda x|^2$.

\subsection{Horizontal radiality}
Write $a(x)=N(x,0)$ and $S=|DN|^2$. Evenness gives $S(x,0)=|\nabla a|^2$ and
\[
 \nabla_zS(x,0)=N_{zz}(x,0)[x,\nabla a].
\]
Indeed $DN$ at $z=0$ equals $\nabla a$ and differentiation in any central direction $v$ leaves in the first derivative of $DN$ precisely $J_{N_{zz}v}x/2$, since the mixed derivative of the even function is zero. Taking the dot product with $2\nabla a$ gives the claimed formula by the bracket definition. Consequently the zero-order equation in \eqref{van} is equivalent to
\begin{equation}\label{radial}
 0=\nabla a\cdot\nabla|\nabla a|^2+
 \tfrac12[x,\nabla a]^{\mathsf T}N_{zz}(x,0)[x,\nabla a].
\end{equation}
The function $a$ has degree one, and on the unit sphere $|\nabla a|^2=a^2+|\nabla_Sa|^2$, with Euclidean gradient's radial part equal to $a$. Its gradient squared is degree zero, so the first term in \eqref{radial} on the sphere equals $\nabla_Sa\cdot\nabla_S(a^2+|\nabla_Sa|^2)$. At a point maximizing $|\nabla_Sa|^2$, this equals $2a|\nabla_Sa|^2$. The second term in \eqref{radial} is nonnegative by the assumed positive Hessian. Since $a>0$, the maximal value of $|\nabla_Sa|^2$ must be zero. Since $Z=[V,V]\ne0$, the bracket on $\Lambda^2 V$ is nontrivial, so $m\ge2$. The sphere $S^{m-1}$ is therefore connected, and $a$ is constant there. Rescaling $N$ makes this constant one.

\subsection{The quadratic equations}
We now have the even Taylor expansion
\[
 F=r^4+z^{\mathsf T}L(x)z+T(x,z)+O(|z|^6),\qquad T=F_{[4]} .
\]
The matrix $L$ is symmetric positive definite by the positive Hessian of $N$, and its coefficients are of degree zero in $x$ by the group homogeneity. The coefficients of $T$ have degree $-4$. Smoothness near $z=0$ for each $x\ne0$ justifies taking the finite Taylor coefficients used below, including after spatial differentiation.

Write $H_{[2]}=z^{\mathsf T}Pz$. The horizontal derivative components of $F$ through degree two are $4r^2x$, $J_{Lz}x$, and $\nabla_x(z^{\mathsf T}Lz)$. In the squared norm the constant is $16r^6$, the linear term vanishes by skewness, and the degree-two term from the first and last components vanishes by the zero-degree homogeneity of $L$. Dividing by $16F$ gives $H_{[0]}=r^2$, $H_{[1]}=0$, and
\begin{equation}\label{P}
 P=\frac{LAL-16r^2 L}{16r^4}.
\end{equation}
In the degree-two term of $R$, the derivative of $H_{[2]}$ along the radial part $4r^2x$ contributes $-8r^2H_{[2]}$, since the coefficients of $H_{[2]}$ have degree $-2$. The pairing of the two degree-one vertical-gradient contributions is $z^{\mathsf T}LAPz$, while $-8H^2$ contributes $-16r^2H_{[2]}$. The pairing $\nabla_xF_{[2]}\cdot2x$ vanishes by homogeneity. Any central derivative of $H_{[3]}$ paired with $x$ vanishes by skewness. Thus
\[
 R_{[2]}=z^{\mathsf T}(LAP-24r^2P)z.
\]
The constant term of the second equation in \eqref{van} is
\[
 4(m+2)r^2+\tfrac12\operatorname{tr}(AL)=4(Q+2)r^2,
 \qquad \operatorname{tr}(AL)=16dr^2 .
\]
Introduce the symmetric nonnegative matrix $M=L^{1/2}AL^{1/2}$. The equality $R_{[2]}=0$ together with \eqref{P}, after multiplication by the inverse square roots of $L$, gives
\[
 (M-24r^2I)(M-16r^2I)=0.
\]
For example $LAL=L^{1/2}ML^{1/2}$ and $LAP=L^{1/2}M(M-16r^2I)L^{1/2}/(16r^4)$, so the ordinary quadratic form equals this symmetric polynomial's form. The eigenvalues of $M$ are thus either $16r^2$ or $24r^2$; the trace equality is exactly $\operatorname{tr}M=16dr^2$, forcing all $d$ eigenvalues to take the smaller value. In particular $A$ is invertible, $P=0$, and
\begin{equation}\label{B}
 L=16 B,\qquad B(x)=r^2A(x)^{-1}.
\end{equation}

\subsection{The quartic equations}
Put $U=z^{\mathsf T}Bz$. Differentiating $B=r^2A^{-1}$ and $\lambda^{\mathsf T}A\lambda=|J_\lambda x|^2$ gives
\begin{equation}\label{gradU}
 \nabla_xU=2r^{-2}(Ux+J_{Bz}^2x),\qquad
 \langle J_{Bz}x,\nabla_xU\rangle=0 .
\end{equation}
To verify the first, differentiate the inverse: $\partial B=2x_a A^{-1}-r^2A^{-1}(\partial A)A^{-1}$. Pair with $z$; the derivative of the quadratic form of $A$ at $Bz$ in the $x_a$ direction equals $2\langle J_{Bz}x,J_{Bz}e_a\rangle=-2(J_{Bz}^2x)_a$, and the powers of $r$ give \eqref{gradU}. The second equality uses skewness and the fact that $J_{Bz}$ commutes with its square. In particular $H_{[3]}=0$: the potentially nonzero cubic pairing is proportional to $\nabla_x U\cdot J_{Bz}x$, and the pairing of $x$ with the central derivative of the quartic term vanishes.

We calculate the fourth Taylor part of $|DF|^2$. The radial component $4r^2x$ paired twice with $\nabla_x T$ contributes $8r^2x\cdot\nabla_x T=-32r^2T$. The linear component $16J_{Bz}x$ paired twice with $(1/2)J_{\nabla_zT}x$ contributes $16(Bz)^{\mathsf T}A\nabla_zT=64r^2T$ since $BA=r^2I$ and $z\cdot\nabla_z T=4T$. The square of the degree-two component is $256|\nabla_xU|^2$. The zero-order and lower-order terms also account for cancellation of the quadratic terms in $H$ by \eqref{B}. Dividing by $16F$ and using the degree-four contribution of the denominator yields
\[
 H_{[4]}=T/r^2+16r^{-4}|\nabla_xU|^2.
\]
For $R_{[4]}$ the pairing $\nabla_x T\cdot2x$ contributes $-8T$. The coefficients of $H_{[4]}$ have $x$-degree $-6$, so the radial derivative of it contributes $-24r^2H_{[4]}$. Its central derivative paired with degree-one $DF$ contributes $8r^2z\cdot\nabla_zH_{[4]}=32r^2H_{[4]}$; the quadratic $H$ term is zero and the square term contributes $-16r^2H_{[4]}$. A possible derivative of $H_{[5]}$ paired with the radial vector again vanishes by skewness. Combining gives
\[
 R_{[4]}=-8T-8r^2H_{[4]}=0,\qquad
 T=-8r^{-2}|\nabla_xU|^2 .
\]
Now expand $\Delta_H$:
it equals $\Delta_x$ plus the mixed term $\sum_{a}(J_{e_a}x)\cdot\nabla_x\partial_{z_a}$ and the vertical term $A:\nabla_z^2/4$; the derivative of the linear horizontal coefficient sums to zero by skewness. On an even function the mixed term only has odd vertical degree. The degree-two harmonic equation thus gives
\[
 16\Delta_x U+\tfrac14 A:\nabla_z^2 T=0.
\]
For any symmetric matrix $C$,
$A:\nabla_z^2(z^{\mathsf T}Cz)^2=8z^{\mathsf T}CACz+4\operatorname{tr}(AC)z^{\mathsf T}Cz$, by differentiating the square of the quadratic form. Substituting the formula for $T$ and $A=r^2 B^{-1}$ into the last equation yields the symmetric matrix equation
\begin{equation}\label{matrix}
 \Delta_x B=\sum_a B_aB^{-1}B_a+
              \tfrac12\sum_a\operatorname{tr}(B^{-1}B_a)B_a,
 \qquad B_a=\partial_{x_a}B .
\end{equation}
Because $B$ is degree zero in $x$, the equation on the unit sphere is identical using the spherical Laplacian and an orthonormal tangent frame. The next argument shows that its smooth positive definite solutions on the compact sphere are constant.

\begin{lemma}\label{energy}
Let $B$ be a smooth positive definite symmetric matrix field on a closed connected Riemannian manifold, with $B\le MI$. Write $E$ for the left side minus the right side of \eqref{matrix}, computed in local orthonormal frames. For $\omega=(\det B)^{-1/2}$,
\[
 \int\omega\norm{\nabla B}_{\rm HS}^2\le M\int\omega(\operatorname{tr} E)_- .
\]
In particular every solution of \eqref{matrix} on the manifold is constant.
\end{lemma}
\begin{proof}
Jacobi's determinant formula gives
$\nabla_a\omega=-\tfrac12\omega\operatorname{tr}(B^{-1}B_a)$.
The product rule, applied componentwise to the matrix field, gives
\[
 \operatorname{div}(\omega\nabla B)
 =\omega\bigg(\sum_a B_a B^{-1}B_a+E\bigg).
\]
Take the matrix trace and integrate. The divergence term integrates to zero on the closed manifold. Since $B^{-1}\ge M^{-1}I$ and each $B_a$ is symmetric,
\[
 \operatorname{tr}(B_a B^{-1}B_a)
 =\norm{B^{-1/2}B_a}_{\rm HS}^2\ge M^{-1}\norm{B_a}_{\rm HS}^2 .
\]
This proves the estimate; when $E=0$ the nonnegative continuous integrand vanishes. Connectedness gives constancy.
\end{proof}

Applying Lemma~\ref{energy} on the connected sphere $S^{m-1}$ shows that $B$ is constant. Consequently $A=r^2 B^{-1}$. By the definition of $A$,
\[
 |J_\lambda x|^2=|x|^2\lambda^{\mathsf T}B^{-1}\lambda
\]
for every $x,\lambda$. As $J_\lambda$ is skew-adjoint, polarization in $x$ gives $J_\lambda^2=-(\lambda^{\mathsf T}B^{-1}\lambda)I$. Taking the trace and using \eqref{norm} identifies $B=I$ in the distinguished coordinates. Conversely the H-type gauge furnished by Kaplan's formula has normalized fourth power $F=r^4+16|z|^2$, for which the Clifford relations give $|DF|^2=16r^2 F$, hence $H=r^2$. Thus $DF\cdot DH=8r^4$ and $R=0$. The zero set of the three jet norms is exactly the H-type set. These statements hold over every horizontal $x\ne0$ since the prescribed horizontal unit sphere determines each homogeneous coefficient under dilation.

\section{Infinitesimal rigidity at an H-type bracket}\label{sec:infinitesimal}
To obtain the linear comparison in Theorem~\ref{jets}, we determine the kernel of the first variation of the jet map at an H-type bracket. Let $J$ and the normalized gauge $F$ vary smoothly along a curve through an H-type bracket, preserving \eqref{norm} and the horizontal sphere average. At the base point $A=r^2I$, $F=r^4+16|z|^2$ and $H=r^2$. Suppose the first variation of all tested jets is zero. Because $R=8F(N\Delta_\infty N)$, this implies that the vertical coefficients $\dot R_{[0]},\dot R_{[2]},\dot R_{[4]}$ vanish. The group homogeneity propagates these identities to the whole horizontal section away from zero. The gauges satisfy the harmonic equation throughout the curve.

Write
\[
 \dot F_{[0]}=r^2 p(x),\quad
 \dot F_{[2]}=z^{\mathsf T}K(x)z,\quad
 \dot A=D_0(x),\quad
 Y_z=(J_zx)\cdot\nabla_x .
\]
Here $p$ is of degree two in $x$, $K$ is a symmetric degree-zero matrix field, and $D_0$ has degree two. Unmarked $J$ is evaluated at the base point; write $Y_a=Y_{e_a}$ in the vertical coordinate basis. Differentiating $16FH=|DF|^2$ gives
\begin{equation}\label{linearH}
 \dot H_{[0]}=p,\qquad
 \dot H_{[1]}=2r^{-2}Y_zp,\qquad
 \dot H_{[2]}=r^{-4}z^{\mathsf T}(16D_0+r^2K-16pI)z .
\end{equation}
For the constant term, the squared-gradient variation is
$8r^2x\cdot\nabla_x(r^2p)=32r^4p$ by homogeneity, whereas the product variation is $16r^4\dot H_{[0]}+16r^4p$. For the linear term, the pairing of $16J_zx$ and $\nabla_x(r^2p)$ yields $32r^2Y_zp$; all pairings of $x$ with a skew image of $x$ vanish. For the quadratic term, the radial derivative of $K$ vanishes, since $x\cdot\nabla_xK=0$. The pairings of two vertical derivatives contribute
$z^{\mathsf T}(256D_0+32r^2K)z$: indeed the base vertical part is $16J_zx$, its bracket variation contributes $256z^{\mathsf T}D_0z$, and the variation from the new quadratic coefficient contributes $32r^2 z^{\mathsf T}Kz$. The product on the left subtracts $16r^2z^{\mathsf T}Kz+256p|z|^2$, leaving the third formula in \eqref{linearH}.

The base horizontal derivative of $F$ acts on scalar functions by
\[
 DF\cdot D=4r^2x\cdot\nabla_x+16Y_z+8r^2z\cdot\nabla_z.
\]
The variation of this operator on $r^2$ equals $2x\cdot\nabla_x\dot F$, because both $J$ and $\dot J$ are skew. Accordingly, using the group degree two of $\dot H$ and differentiating $R=DF\cdot DH-8H^2$,
\[
 \dot R_{[j]}=(8-4j)\dot F_{[j]}-8r^2\dot H_{[j]}
                         +16Y_z\dot H_{[j-1]} .
\]
The degree-two vanishing gives
\begin{equation}\label{linearR}
 z^{\mathsf T}(16D_0+r^2K-16pI)z=4Y_z^2p.
\end{equation}
The constant coefficient of the harmonic equation $\Delta_HF=4(Q+2)H$ varies by
\begin{equation}\label{linearL}
 r^2\Delta_xp+(2m+8)p+8\operatorname{tr}D_0+
 \tfrac12 r^2\operatorname{tr}K=4(Q+2)p.
\end{equation}
Here $\Delta_x(r^2p)=r^2\Delta_xp+(2m+8)p$, and the vertical second derivative of the quadratic coefficient contributes the final two trace terms. Taking the matrix trace of \eqref{linearR} gives
$16\operatorname{tr}D_0+r^2\operatorname{tr}K-16dp=4\sum_aY_a^2p$.
Eliminating the traces from \eqref{linearL}, with $Q=m+2d$, yields
$r^2\Delta_xp-2mp+2\sum_aY_a^2p=0$. On the unit sphere the degree-two homogeneity converts this to
\[
 \Delta_S p+2\sum_a Y_a^2p=0.
\]
Each $Y_a$ generates orthogonal rotations and therefore preserves spherical measure. Multiplying the equation by $p$ and integrating by parts gives
$\int(|\nabla_Sp|^2+2\sum_a|Y_ap|^2)=0$.
Thus $p$ is constant on the sphere; differentiation of the horizontal normalization gives zero average of $p$, so it is identically zero. Equation \eqref{linearR} now yields $K=-16r^{-2}D_0$. This expresses $L=16r^2A^{-1}$ to first order.

The quartic coefficient identities leading to \eqref{matrix} use only $F_{[0]}=r^4$, $L=16r^2A^{-1}$, the two harmonic coefficients, the three vanishing residual coefficients, and differentiation and inversion of matrices which are invertible at the base point. All these equations hold to first order along the curve. Perform the same algebra over the dual-number ring $\R[\varepsilon]/(\varepsilon^2)$, in which invertibility of the constant matrix part defines unique inverses. Hence \eqref{matrix} holds to first order. At $B=I$ the first variation of its right side is zero because every $B_a=0$. We conclude that $\Delta_S\dot B=0$, so the componentwise integration of each scalar Laplace equation gives a constant matrix $\dot B$ on the sphere. Since $D_0=-r^2\dot B$, the normalization
$\fint_{S^{m-1}} |J_\lambda x|^2\,dx=-\operatorname{tr}(J_\lambda^2)/m=|\lambda|^2$
shows that $\fint D_0=0$. In particular $\dot B=D_0=0$. Equivalently any such variation satisfies
\begin{equation}\label{cliffordlinear}
 J_\lambda\dot J_\lambda+\dot J_\lambda J_\lambda=0
 \quad\text{for every }\lambda ,
\end{equation}
by differentiating the quadratic form $|J_\lambda x|^2$ and polarizing in $x$.

\section{Quantitative comparison}\label{sec:quant}
Let $\mathcal M$ be the compact smooth manifold of ordered $d$-tuples of skew-adjoint $m\times m$ matrices satisfying
$-\operatorname{tr}(J_aJ_b)/m=\delta_{ab}$.
It is the Stiefel manifold of orthonormal $d$-frames in the real skew matrices with the indicated inner product. Every such tuple defines a surjective bracket and every normalized bracket under consideration arises this way. Denote by $\mathcal C$ its closed subset of Clifford tuples. Define
\[
 \Phi(J)(\lambda)=I+J_\lambda^2\quad (|\lambda|=1),\qquad
 \eta(J)=\sup_{|\lambda|=1}m^{-1/2}\norm{\Phi(J)(\lambda)}_{\rm HS}.
\]
For any unit distinguished covector $\lambda$,
$\operatorname{tr}\Phi(J)(\lambda)=0$. Any other covector inner product has some positive radius $\sqrt{t(\lambda)}$ along this direction for its unit ellipsoid. Orthogonality to $I$ in the matrix Hilbert--Schmidt inner product gives
\[
 m^{-1}\norm{I+tJ_\lambda^2}_{\rm HS}^2
 =(1-t)^2+t^2m^{-1}\norm{\Phi(J)(\lambda)}_{\rm HS}^2.
\]
In a direction maximizing the last norm, the minimum over $t>0$ is $\eta^2/(1+\eta^2)$, obtained by differentiating the scalar quadratic. This is a lower bound for the squared deviation regardless of the unit ellipsoid. Taking the inner product whose unit sphere has constant squared radius $t=(1+\eta^2)^{-1}$ achieves that same upper bound simultaneously in every direction. Thus the metric optimization is given exactly by
\begin{equation}\label{eta}
 \delta(G)=\frac{\eta(J)}{\sqrt{1+\eta(J)^2}} .
\end{equation}
In particular $\delta$ and $\eta$ are comparable on the compact normalized parameter space. This calculation specifies a distinguished scalar metric optimizer within the existence theorem of \cite{NT}.

Let $\mathcal T(J)$ denote the three continuous tensor fields on the horizontal sphere in the definition of $\mathcal E$, in the product space with the maximum supremum tensor norm, so $\norm{\mathcal T(J)}=\mathcal E(G)$. The heat-kernel estimates in Section~\ref{sec:heat} imply that $\mathcal T$ is smooth in the normalized bracket into this normed space: derivatives of any fixed order under the integral representation \eqref{potential} converge uniformly on the sphere in a neighborhood of each surjective bracket. Both $\Phi$ and $\mathcal T$ extend smoothly to a neighborhood of $\mathcal M$ in the vector space of all bracket tuples, using the same coordinates and the gauge normalization in that neighborhood. They have identical zero set $\mathcal C$ on $\mathcal M$ by the classification.

\begin{lemma}[Infinitesimal Clifford rigidity]\label{lem:clifford}
Let $J^0\in\mathcal C$. A skew-adjoint tuple $K=(K_a)$ satisfies the linearized Clifford equations
\[
 J^0_aK_b+K_aJ^0_b+J^0_bK_a+K_bJ^0_a=0
 \quad(1\le a,b\le d)
\]
if and only if $K_a=[S,J_a^0]$ for a skew-adjoint matrix $S$ and every $a$.
\end{lemma}
\begin{proof}
These equations are the polarization of \eqref{cliffordlinear}. Consider the finite group generated by $c,e_1,\dots,e_d$ with relations
$c^2=1$, $c$ central, $e_a^2=c$, and $e_ae_b=ce_be_a$ for $a\ne b$.
Every word reduces to a word $c^\epsilon e_1^{\epsilon_1}\cdots e_d^{\epsilon_d}$ with binary exponents, so the group is finite. There is an orthogonal representation $\rho$ taking $c$ to $-I$ and $e_a$ to $J_a^0$. There is also a representation over $\R[\varepsilon]/(\varepsilon^2)$ taking $e_a$ to $J_a^0+\varepsilon K_a$ and $c$ to $-I$. The linearized equations give the relations, and each generator is orthogonal since
\[
 (J_a^0+\varepsilon K_a)^{\mathsf T}(J_a^0+\varepsilon K_a)
 =-(J_a^0+\varepsilon K_a)^2=I.
\] Write the dual-number representation as $\rho(g)+\varepsilon\dot\rho(g)$. Then
\[
 U(g)=\dot\rho(g)\rho(g)^{-1},\qquad
 U(gh)=U(g)+\rho(g)U(h)\rho(g)^{-1}.
\]
Orthogonality of the dual-number representation gives $\dot\rho(g)\rho(g)^{\mathsf T}+\rho(g)\dot\rho(g)^{\mathsf T}=0$, so $U(g)$ is skew-adjoint. Let $S$ be the group average of $U(h)$. Summing the last identity over $h$ and using that multiplication by $g$ permutes the group gives
$U(g)=S-\rho(g)S\rho(g)^{-1}$.
Consequently $K_a=[S,J_a^0]$ for every $a$. Conversely any such commutator is the derivative of the tuple $e^{tS}J_a^0e^{-tS}$, which remains Clifford and normalized for every $t$. \end{proof}

For $D\Phi$ at a Clifford tuple, Lemma~\ref{lem:clifford} identifies the derivative kernel within the tangent space of $\mathcal M$. For $D\mathcal T$, Section~\ref{sec:infinitesimal} proves inclusion in that kernel; every orthogonal conjugation curve stays in $\mathcal C$ and therefore gives the reverse inclusion. We now compare the two map norms to the Euclidean distance to $\mathcal C$, with any fixed Euclidean norm of the matrix tuple. If $\mathcal C$ is empty, both norms have positive minima and finite maxima on $\mathcal M$, which suffices. Otherwise each map $W=\Phi$ or $\mathcal T$ satisfies
\[
 \norm{W(J)}\le C\dist(J,\mathcal C)
\]
by smoothness on a neighborhood of the compact set near $\mathcal C$, the vanishing on $\mathcal C$, and boundedness farther away. For the reverse bound, suppose there is a sequence $J_i\notin\mathcal C$ with $\norm{W(J_i)}/\dist(J_i,\mathcal C)\to0$. Choose a nearest point $J_i^0\in\mathcal C$ and put $s_i=\norm{J_i-J_i^0}$, $K_i=(J_i-J_i^0)/s_i$. Compactness of $\mathcal M$ and the zero set identity force $s_i\to0$. Pass to a subsequence with $J_i,J_i^0\to J^0$ and $K_i\to K$, $\norm K=1$. Differentiation of the defining Stiefel equations, or Taylor expansion of those equations at $J_i^0$, shows $K$ belongs to $T_{J^0}\mathcal M$. Uniform first-order expansion of the smooth map at $J_i^0$ gives $DW(J^0)K=0$. Hence by the preceding kernel description there is a skew matrix $S_0$ with $K_a=[S_0,J_a^0]$.

For each fixed skew matrix $S$, the nearest-point property of $J_i^0$ implies
\[
 \sum_a\langle J_{i,a}-J_{i,a}^0,[S,J_{i,a}^0]\rangle=0,
\]
by differentiating the squared distance to its orthogonal conjugation curve at the minimizing parameter zero (the tuple inner product is taken consistently with the chosen Euclidean norm). Divide by $s_i$ and pass to the limit. Taking $S=S_0$ gives $\norm K^2=0$, a contradiction. We have proved both-sided distance comparisons for the two maps. Combining these with \eqref{eta} proves Theorem~\ref{jets}, including its linear exponent and uniformity over all normalized brackets of the fixed dimensions.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and OpenAI Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}